\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,tikz}
\usepackage[a4paper,textwidth=153mm,textheight=234mm,centering,headsep=12pt]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Vertices on rainbow pentagons in nearly balanced colourings of complete graphs},pdfauthor={Guoqing Wang and Jun Yue}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{problem}{Problem}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\sm}{\setminus}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\OK}{\mathcal C}
\title[Vertices on rainbow pentagons]{Vertices on rainbow pentagons in nearly balanced colourings of complete graphs}
\author[G. Wang]{Guoqing Wang}
\address{Guoqing Wang, School of Mathematical Sciences, Tiangong University, Tianjin 300387, P.R. China}
\email{gqwang1979@aliyun.com}
\author[J. Yue]{Jun Yue}
\address{Jun Yue, School of Mathematical Sciences, Tiangong University, Tianjin 300387, P.R. China}
\email{yuejun06@126.com}
\date{}
\begin{document}
\begin{abstract}
A cycle in an edge-coloured graph is rainbow if its edges have pairwise
distinct colours. Erd\H{o}s asked whether there exists $\eps>0$ such that
every five-edge-colouring of a sufficiently large complete graph $K_n$
with minimum degree greater than $(1-\eps)n/5$ in each colour contains a
rainbow pentagon. In this paper, we answer this question affirmatively in
a stronger form: for every $\eta>0$ there exists $\eps>0$ such that, under
the same degree condition, at least $(4/5-\eta)n$ vertices each lie on
$\Omega_\eta(n^4)$ rainbow pentagons. The constant $4/5$ is best possible
even when all colour degrees are equal. We also characterize the limiting
extremal structure and establish a stability theorem.
\end{abstract}
\maketitle
\section{Introduction}
A subgraph of an edge-coloured graph is \emph{rainbow} if its edges have
pairwise distinct colours. For a positive integer $q$, write
$[q]=\{1,\ldots,q\}$. In an edge-colouring of $K_n$ with colours in $[q]$,
let $d_i(v)$ denote the degree of $v$ in the spanning subgraph of colour
$i$. The colouring is \emph{completely balanced} if $d_i(v)=(n-1)/q$
for every vertex $v$ and every $i\in[q]$.

Erd\H{o}s and Tuza~\cite{ET} asked for which graphs $F$ every completely
balanced $|E(F)|$-edge-colouring of a sufficiently large complete graph
contains a rainbow copy of $F$. Clemen and Wagner~\cite{CW} gave a negative
answer for $K_4$, and Axenovich and Clemen~\cite{AC} obtained further
counterexamples for larger cliques.

For $C_4$, Erd\H{o}s and Tuza~\cite{ET} proved that for some $c>0$ and all sufficiently large $n$, every
four-edge-colouring of $K_n$ with $d_i(v)\ge(1/4-c)n$ for all $v$ and $i$
contains a rainbow $C_4$. Erd\H{o}s posed the corresponding question for
pentagons in 1996; see also Tuza~\cite{T}.
\begin{problem}[Erd\H{o}s {\cite{E}}]
Does there exist $\eps>0$ such that, for every sufficiently large $n$,
every five-edge-colouring of $K_n$ satisfying
\[
             d_i(v)>(1-\eps)n/5
             \qquad\text{for every vertex $v$ and every colour $i$}
\]
contains a rainbow pentagon?
\end{problem}

For completely balanced colourings, necessarily $n=5d+1$ for some
integer $d$. Computer-assisted results of \texttt{6l5uar}~\cite{S} and
Fraser~\cite{F} guarantee a rainbow pentagon for all sufficiently large
$d$; in particular, $d\ge36$ suffices by~\cite{S}.

Let $r(v)$ denote the number of undirected rainbow pentagons containing
$v$. The following theorem answers Erd\H{o}s's question independently
of the computational certificates and determines the asymptotically
optimal proportion of vertices lying on $\Omega(n^4)$ rainbow pentagons.
\begin{theorem}\label{main}
For every $\eta>0$ there exist $\eps,\gamma>0$ and a positive integer
$n_0$ such that the following holds for every $n\ge n_0$.
If an edge-colouring of $K_n$ with colours in $[5]$ satisfies
$d_i(v)\ge(1-\eps)n/5$ for every $v\in V(K_n)$ and $i\in[5]$, then
\[
             |\{v:r(v)\ge\gamma n^4\}|\ge (4/5-\eta)n.
\]
The constant $4/5$ is best possible even under complete balance.
\end{theorem}

The extremal examples and stability theorem use the same five-part
pattern. Given a partition $V_0,\ldots,V_4$ with \emph{central part}
$V_0$, let $\OK_{ab}$ denote the permitted colours on edges between
$V_a$ and $V_b$ (within $V_a$ if $a=b$):
\begin{equation}\label{pattern}
 \OK_{aa}=\{5\},\qquad \OK_{0i}=\OK_{i0}=\{i\},\qquad
 \OK_{ij}=[4]\sm\{i,j\}
\end{equation}
for $0\le a\le4$ and distinct $i,j\in[4]$ (see Figure~\ref{fig:pattern}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,part/.style={circle,draw,fill=white,inner sep=2pt,minimum size=8mm},lab/.style={fill=white,inner sep=1.2pt,font=\small}]
\begin{scope}[xshift=-2.75cm]
\node[part](p) at(0,0){$V_0$};
\foreach \i/\a in {1/135,2/45,3/-45,4/-135}{
\node[part](a\i) at (\a:2.02){$V_{\i}$};
\draw (p)--node[lab]{$\i$}(a\i);}
\end{scope}
\begin{scope}[xshift=2.65cm]
\node[part](a) at(0,1.85){$V_1$};
\node[part](b) at(2.16,-1.42){$V_2$};
\node[part](c) at(-2.16,-1.42){$V_3$};
\node[part](d) at(0,-.29){$V_4$};
\draw(a)--node[lab]{$3,4$}(b)--node[lab]{$1,4$}(c)--node[lab]{$2,4$}(a);
\draw(a)--node[lab]{$2,3$}(d);
\draw(b)--node[lab]{$1,3$}(d);
\draw(c)--node[lab]{$1,2$}(d);
\end{scope}
\end{tikzpicture}
\caption{Permitted colours in~\eqref{pattern}. All edges within parts have colour $5$.}
\label{fig:pattern}
\end{figure}

\begin{theorem}[Stability]\label{stability}
Fix $\alpha>0$. For each $n$, let $G_n$ be a copy of $K_n$ with an
edge-colouring in $[5]$, and let $X_n\subseteq V(G_n)$ satisfy
$|X_n|\ge\alpha n$. Suppose, as $n\to\infty$, that
\[
 \max_{v\in V(G_n),\,i\in[5]}|d_i(v)-n/5|=o(n)
 \qquad\text{and}\qquad
 \max_{v\in X_n}r(v)=o(n^4).
\]
Then, after permuting the colours for each $n$, there is a partition
$V_0,\ldots,V_4$ of $V(G_n)$ such that
\begin{enumerate}
\item $|V_a|=n/5+o(n)$ for $0\le a\le4$ and $|X_n\sm V_0|=o(n)$,
\item all but $o(n^2)$ edges have colours permitted by~\eqref{pattern}, and
\item for distinct $i,j\in[4]$, each of the two colours in $\OK_{ij}$
occurs on $\tfrac12|V_i||V_j|+o(n^2)$ edges between $V_i$ and $V_j$.
\end{enumerate}
In particular, if $|X_n|=(1/5+o(1))n$, then
$|X_n\triangle V_0|=o(n)$.
\end{theorem}

\begin{proposition}[Sharpness]\label{exact}
For every positive even integer $m$, there exist the following
edge-colourings.
\begin{enumerate}
\item A five-edge-colouring of $K_{5m}$ with $d_5(v)=m-1$ and $d_i(v)=m$
for every $v$ and $i\in[4]$, in which at least $m$ vertices lie on no
rainbow pentagon.
\item A completely balanced five-edge-colouring of $K_{5m+1}$ in which
at least $m$ vertices each lie on $O(m^3)$ rainbow pentagons.
\end{enumerate}
\end{proposition}
\begin{proof}
First observe that in a colouring satisfying~\eqref{pattern}, no rainbow
pentagon meets $V_0$. Otherwise its unique edge of colour $5$ has both
ends in the same part. Contracting this edge at the level of the parts
gives a closed walk $0,i,j,k,0$ whose four edges have distinct colours
in $[4]$. Consecutive indices are distinct. If $i=k$ or $j=0$, two
edges have the same colour, a contradiction. Otherwise $i,j,k$ are
distinct nonzero indices, and none of the four edges can have colour
$j$, again a contradiction.

Partition $V(K_{5m})$ into five sets $V_0,\ldots,V_4$ of size $m$
and use the unique permitted colour wherever~\eqref{pattern} prescribes
one. Split each outer part $V_i$ into halves $V_i^0,V_i^1$. For each pair
of outer parts use one permitted colour between halves with equal
superscripts and the other between halves with unequal superscripts.
For the pairs $(1,2),(2,3),(3,4),(4,1)$, choose $3,4,1,2$, respectively,
as the colour on edges between halves with equal superscripts.
For the remaining pairs, $(1,3)$ and $(2,4)$, either choice works.

Every vertex has degree $m-1$ in colour $5$. A vertex in $V_0$ has
degree $m$ in each other colour. If $v\in V_i$ with $i\in[4]$, its
$m$ edges to $V_0$ have colour $i$, and for each $j\in[4]\sm\{i\}$
it has $m/2$ edges of colour $j$ to each of the two parts indexed by
$[4]\sm\{i,j\}$. This proves part~(1).

For part~(2), take a perfect matching between the two halves in each of
the following four pairs:
\[
 (V_1^1,V_2^1),\quad (V_2^0,V_3^0),\quad
 (V_3^1,V_4^1),\quad (V_4^0,V_1^0).
\]
Their union $M$ covers every vertex outside $V_0$ exactly once and has
$m/2$ edges of each colour in $[4]$. Add a vertex $u$ joined to $V_0$
in colour $5$. For each $ab\in M$ of colour $i$, give $ua$ and $ub$
colour $i$ and recolour $ab$ with colour $5$. Every original vertex gains one edge of colour $5$ without changing
its degree in any other colour. The new vertex $u$ has degree $m$ in
each colour.

Fix $v\in V_0$. A rainbow pentagon through $v$ must contain $u$ or
a recoloured edge of $M$. On a fixed set of five vertices, there are twelve undirected pentagons,
exactly six of which contain a prescribed edge. Since
$|M|=2m$ and $v$ is not covered by $M$, a union bound gives
\[
 r(v)\le 12\binom{5m-1}{3}+6|M|\binom{5m-2}{2}
 \le 250m^3+150m^3=400m^3.\qedhere
\]
\end{proof}

The remainder of the paper is organized as follows.
Section~\ref{sec:walks} states the graphon structure theorem and establishes
preliminary lemmas on coloured two-edge walks.
Section~\ref{sec:structure} proves the structure theorem.
Section~\ref{sec:mainproofs} transfers the graphon theorem to finite colourings
and proves Theorems~\ref{main} and~\ref{stability}.

\section{Balanced colourings and two-edge walks}\label{sec:walks}
In this section we formulate the structure theorem for balanced graphons
and establish the restrictions on coloured two-edge walks needed in its
proof.

A $q$-coloured graphon is a tuple $W=(W_1,\ldots,W_q)$ of symmetric
measurable functions $W_i:[0,1]^2\to[0,1]$ such that
$\sum_{i=1}^q W_i=1$ almost everywhere. Write $\mu$ for Lebesgue measure
on $[0,1]$; when no domain is specified, integration is over $[0,1]$
in each variable. A five-coloured graphon is \emph{balanced} if
$\int W_i(x,y)\,dy=1/5$ for every $i\in[5]$ and almost every $x$.
We write $\one_A$ for the indicator of a set or condition $A$.

Let $S_5$ be the symmetric group on $[5]$. For $x_0=x_5=x$, define
the rooted rainbow pentagon density by
\[
 R(x)=\sum_{\pi\in S_5}\int_{[0,1]^4}
       \prod_{j=1}^5 W_{\pi(j)}(x_{j-1},x_j)
       \,dx_1\,dx_2\,dx_3\,dx_4.
\]
Summing the integrand over all assignments of colours, not necessarily
distinct, gives one almost everywhere. Hence $0\le R(x)\le1$ for almost
every $x$. Let $Z=\{x:R(x)=0\}$, and call its elements \emph{exceptional
points}.

Colour $i$ is present on $(x,y)$ if $W_i(x,y)>0$. All edges between
measurable sets $A,B\subseteq[0,1]$ have colour $i$ if $W_i=1$ almost
everywhere on $A\times B$. We identify sets and functions up to null
sets and interpret assertions about pairs almost everywhere, unless
otherwise specified.

\begin{theorem}\label{structure}
In a balanced five-coloured graphon the set of exceptional points
has measure either $0$ or $1/5$. In the latter case, after permuting
the colours, there is a partition into five sets $V_0,\ldots,V_4$ of
measure $1/5$ each with the following properties.
\begin{enumerate}
\item All edges within each part have colour $5$.
\item All edges between $V_0$ and $V_i$ have colour $i$ for $i\in[4]$.
\item For distinct $i,j\in[4]$, only the colours in $[4]\sm\{i,j\}$
occur between $V_i$ and $V_j$, and each accounts for half the edge
measure between these parts.
\end{enumerate}
In this case $Z=V_0$ up to a null set, and for almost every $x\in Z$,
$W_5(x,\cdot)=\one_{V_0}$ and $W_i(x,\cdot)=\one_{V_i}$ for $i\in[4]$.
Conversely, in every balanced graphon with these properties, the
exceptional set is $V_0$ up to a null set.
\end{theorem}

Define the row pseudometric
\[
 \rho(x,z)=\sum_{i=1}^5\|W_i(x,\cdot)-W_i(z,\cdot)\|_1
\]
and the classes $\mathcal R_i(x)=\{z:W_i(z,\cdot)=W_i(x,\cdot)\text{ in }L^1\}$.
\begin{lemma}\label{typical}
There is a measurable set $X_0$ of full measure such that, for every
$x\in X_0$, every $\rho$-ball about $x$ has positive measure. Moreover,
for each $i\in[5]$ with $\mu(\mathcal R_i(x))>0$, every such ball
meets $\mathcal R_i(x)$ in a set of positive measure.
\end{lemma}
\begin{proof}
The map $x\mapsto (W_1(x,\cdot),\ldots,W_5(x,\cdot))$ takes values
in the separable space $(L^1[0,1])^5$. It is measurable because distances
to fixed elements are measurable by integration and the space has a
countable base. Remove the inverse images of all basic open sets whose
inverse images have measure zero. The remaining points satisfy the first assertion.

Each class $\mathcal R_i(x)$ is measurable, as it is a zero
set of the measurable distance to a fixed colour row. For a fixed colour,
the classes of positive measure are pairwise disjoint and hence at most
countably many. Repeat the countable-base argument with measure restricted
to each such class, discarding the resulting exceptional null sets
simultaneously for all five colours. The remaining set is $X_0$.
\end{proof}

For $x,y\in[0,1]$, define the matrix $H_{xy}$ of normalized coloured
two-edge walk densities by
\[
 H_{xy}(i,j)=5\int W_i(x,w)W_j(y,w)\,dw.
\]
In a balanced graphon, $H_{xy}$ is doubly stochastic for almost every
$(x,y)$, since
$\sum_jH_{xy}(i,j)=5\int W_i(x,w)\,dw=1$ and the column calculation
is identical. For almost every fixed $x$, balance and symmetry also give
\begin{equation}\label{mean}
 \int H_{xy}(i,j)\,dy
 =5\int W_i(x,w)\left(\int W_j(y,w)\,dy\right)dw=\frac15.
\end{equation}

Let $P_{xy}$ be the graph on $[5]$ in which distinct colours $i,j$
are adjacent if $H_{xy}(i,j)+H_{xy}(j,i)>0$; its edges record pairs
of distinct colours occurring on two-edge walks from $x$ to $y$
through a set of intermediate points of positive measure.

Suppose that $\mu(Z)>0$. Fix $x\in Z\cap X_0$ such that the balance
conditions hold at $x$, the sections at $x$ satisfy symmetry almost
everywhere, $H_{xy}$ is doubly stochastic for almost every $y$, and
\eqref{mean} holds. By Lemma~\ref{typical} and Fubini's theorem, these
conditions hold for almost every $x\in Z$. For this fixed root, write
$H_y=H_{xy}$ and $P_y=P_{xy}$.

\begin{lemma}\label{join}
For almost every $(y,z)$, if $ab\in E(P_y)$ and $cd\in E(P_z)$
have no common endpoint and $h$ is the remaining colour, then
\begin{equation}\label{connector}
 W_h(y,z)=0.
\end{equation}
\end{lemma}
\begin{proof}
Set $M_{ab}(y)=H_y(a,b)+H_y(b,a)$. By symmetry and Fubini's theorem,
\begin{align*}
 &\iint H_y(a,b)W_h(y,z)H_z(c,d)\,dy\,dz\\
 &\quad=25\int_{[0,1]^4}
 W_a(x,u)W_b(u,y)W_h(y,z)W_d(z,v)W_c(v,x)\,du\,dy\,dz\,dv.
\end{align*}
The integral on the right is a summand in $R(x)=0$, as are the three
integrals obtained by reversing either or both colour pairs. Hence
\[
 \iint M_{ab}(y)W_h(y,z)M_{cd}(z)\,dy\,dz=0.
\]
Its integrand is nonnegative, proving~\eqref{connector}. There are only
finitely many choices of the colours, so the exceptional null sets may
be discarded simultaneously.
\end{proof}
\begin{lemma}\label{loop}
There is a colour, which we may call $5$, such that for almost every
$y$, the graph $P_{xy}-5$ contains no matching of size two. 
\end{lemma}
\begin{proof}
Suppose a colour $h$ does not have the stated property. Since there are
only finitely many matchings of size two on $[5]\sm\{h\}$ and finitely
many orders of their endpoints, there is an ordering $a,b,c,d$ of the
remaining colours such that
\[
             \int H_{xy}(a,b) H_{xy}(c,d)\,dy>0.
\]
For this ordering put $f_h(z)=\int H_y(a,b)H_{zy}(c,d)\,dy$.
Then $f_h(x)>0$ and $|f_h(z)-f_h(x)|\le5\rho(x,z)$.
Moreover $\int W_h(x,z)f_h(z)\,dz=0$, since this integral is $25$
times a term of $R(x)$ corresponding to the order $a,b,d,c,h$.
Consequently $W_h(x,z)=0$ for almost every $z$ in some ball about $x$.

If no colour had the stated property, the intersection of the five
balls centred at $x$ would have positive measure by Lemma~\ref{typical}.
On this intersection, $\sum_{h=1}^5W_h(x,z)=0$ almost everywhere,
contrary to the definition of a graphon.
\end{proof}
Relabel the colours, if necessary, so that colour $5$ has the property
in Lemma~\ref{loop}. For $i\in[4]$ put
\begin{align*}
 U_i&=\{y:5i\in E(P_y)\},&
 E_i&=U_i\cap\bigcup_{j\in[4]\sm\{i\}}U_j,\\
 A_i&=\{y\in U_i:P_y\text{ contains the triangle on }[4]\sm\{i\}\}.
\end{align*}
Let $I=\{i:\mu(A_i)>0\}$. The sets $A_i$ are pairwise disjoint up to null sets
by Lemma~\ref{loop}, since two distinct triangles on four vertices
contain disjoint edges.

\begin{lemma}\label{restrictions}
For every $i\in I$, only colours $5$ and $i$ occur between $A_i$ and
$U_i$, and all edges between $A_i$ and $E_i$ have colour $5$.
Moreover, $\mu(A_j\cap U_i)=0$ for distinct $i,j\in I$.
\end{lemma}
\begin{proof}
For $a\in A_i$, $w\in U_i$ and $h\in[4]\sm\{i\}$, apply
Lemma~\ref{join} to the edge $5i$ of $P_w$ and the edge of $P_a$
with endpoints in $[4]\sm\{i,h\}$. This excludes colour $h$ on $aw$.
If $w\in E_i$, there is another edge $5k$ of $P_w$ with $k\ne i$.
Together with the edge of $P_a$ on $[4]\sm\{i,k\}$, this excludes
colour $i$ on $aw$.

For distinct $i,j\in I$, the triangles in $P_a$ and $P_w$ for
$a\in A_i$ and $w\in A_j$ contain a pair of disjoint edges. By
Lemma~\ref{join}, colour $5$ is absent between $A_i$ and $A_j$.
But $A_j\cap U_i\subseteq E_i$, so all edges between $A_i$ and
$A_j\cap U_i$ have colour $5$. This forces
$\mu(A_i)\mu(A_j\cap U_i)=0$, and $\mu(A_i)>0$ completes the proof.
\end{proof}

\section{Proof of the structure theorem}\label{sec:structure}
Retain the root $x$ and notation of Section~\ref{sec:walks}. We use
the Birkhoff--von Neumann theorem to estimate the density of two-edge
walks from $x$ to $A_i$ with successive colours $5,i$.
\begin{theorem}[{\cite{B,VN}}]\label{bvn}
Every doubly stochastic matrix is a convex combination of permutation
matrices of the same order.
\end{theorem}

Define
\[
 d(y)=\sum_{i\in I}\one_{A_i}(y)H_y(5,i),\qquad
 D=\int d(y)\,dy,\qquad
 L(y)=\tr H_y-1-H_y(5,5)+d(y).
\]
\begin{lemma}\label{lower}
The function $L$ is nonnegative almost everywhere, and
\begin{equation}\label{trace}
              D=\frac15+\int L(y)\,dy>\frac15 .
\end{equation}
\end{lemma}
\begin{proof}
By Theorem~\ref{bvn}, for almost every $y$ we may write
$H_y=\sum_{\sigma\in S_5}\lambda_\sigma P_\sigma$, where $P_\sigma$
is the permutation matrix with its $1$ in position $(i,\sigma(i))$
in row $i$, $\lambda_\sigma\ge0$, and $\sum_\sigma\lambda_\sigma=1$.
In what follows, consider only permutations with $\lambda_\sigma>0$;
then $H_y(i,\sigma(i))>0$ for every $i\in[5]$.

A permutation fixing $5$ must fix at least one other colour:
otherwise a four-cycle or two transpositions on $[4]$ would give a
matching of size two in $P_y-5$, contrary to Lemma~\ref{loop}.

A fixed-point-free permutation cannot be a five-cycle, since deleting
$5$ would leave a path on four colours. Its cycle lengths must therefore
be two and three. If $5$ belonged to the three-cycle, the remaining edge
of that cycle and the transposition would be disjoint in $P_y-5$.
Consequently the permutation consists of a transposition $(5i)$ and
a three-cycle on $[4]\sm\{i\}$.

Let $f(\sigma)$ count the fixed points of $\sigma$. The preceding
restrictions give
\[
 f(\sigma)\ge1+\one_{\{\sigma(5)=5\}}-\one_{\{f(\sigma)=0\}}.
\]
Every fixed-point-free permutation has a transposition $(5i)$ and
forces $y\in A_i$. Outside the null sets $A_i$ with $i\notin I$,
the total weight of these permutations is at most $d(y)$. Taking the
weighted sum of the preceding inequality gives $L(y)\ge0$.

By Cauchy--Schwarz, $H_{xx}(i,i)=5\int W_i(x,w)^2\,dw\ge1/5$.
For every $i,j\in[5]$,
$|H_{xy}(i,j)-H_{xx}(i,j)|\le5\rho(x,y)$. Thus if $\rho(x,y)<1/50$, all diagonal entries of $H_y$
exceed $1/10$. Writing $I_5$ for the identity matrix of order five, assign weight
$1/10$ to $I_5$ and apply Theorem~\ref{bvn} to the doubly stochastic
matrix $(H_y-I_5/10)/(9/10)$. The difference between the two sides
of the preceding inequality is $3$ for the identity permutation.
Thus $L(y)\ge3/10$ on a set of positive measure by Lemma~\ref{typical}.

Finally, equation~\eqref{mean} gives $\int\tr H_y\,dy=1$ and
$\int H_y(5,5)\,dy=1/5$. Integrating the definition of $L$ proves~\eqref{trace}.
\end{proof}

To bound $D$ from above, count these walks by their intermediate point.
For $i\in I$ set
\[
 s_i(z)=5\int_{A_i}W_i(z,a)\,da,\qquad s(z)=\sum_{i\in I}s_i(z).
\]
By balance, $s_i(z)\le1$ for almost every $z$. Interchanging the order
of integration in the definition of $D$ gives
\begin{equation}\label{reverse}
             D=\int W_5(x,z)s(z)\,dz .
\end{equation}
Put $B=\{z:H_z(5,5)=1\}$.
\begin{lemma}\label{upperlemma}
There is a measurable set $Q$ of measure $1/5$ with $W_5(x,\cdot)=\one_Q$.
Moreover, $\mu(B)>0$, $B=\mathcal R_5(x)$ and $B\subseteq Q$ up to
null sets, and
\begin{equation}\label{upper}
 D\le\frac15+\int_B(s(z)-1)\,dz.
\end{equation}
\end{lemma}
\begin{proof}
For almost every $z$ with $s_i(z)>0$, we have $z\notin U_j$ for
every $j\in[4]\sm\{i\}$. Otherwise, the edge $5j$ of $P_z$ and
the edge of $P_a$ on $[4]\sm\{i,j\}$ for $a\in A_i$ would exclude
colour $i$ on almost every edge $za$ by Lemma~\ref{join}. If
$s(z)>1$, then at least two of the $s_i(z)$ are positive. Hence
colour $5$ is isolated in $P_z$, so $H_z(5,5)=1$. Thus $s\le1$
almost everywhere off $B$. Since $D>1/5$ by~\eqref{trace},
equation~\eqref{reverse} implies $\int_B W_5(x,z)\,dz>0$.

For almost every $z\in B$, the functions
$f=W_5(x,\cdot)$ and $g=W_5(z,\cdot)$ satisfy
$\int f=\int g=\int fg=1/5$. Both $f(1-g)$ and $g(1-f)$ vanish almost
everywhere. On the support of $f$, the first vanishing product implies $g=1$,
and the second then implies $f=1$. On the complement of this support,
the second product implies $g=0$, in each case almost everywhere.
Thus $f=g=\one_Q$ for a set $Q$ of measure $1/5$, and
$B$ is precisely the class $\mathcal R_5(x)$ up to null sets.

For almost every $(z,z')\in B^2$, symmetry gives
$\one_Q(z')=W_5(z,z')=W_5(z',z)=\one_Q(z)$. As $\mu(B\cap Q)>0$,
we obtain $B\subseteq Q$ up to null sets. Now
$D=\int_Qs\le\mu(Q\sm B)+\int_Bs$, proving~\eqref{upper}.
\end{proof}

For each $i\in[4]$, both at $z=x$ and for almost every $z\in Q$,
we claim that
\begin{equation}\label{support}
 W_i(z,w)>0\ \Longrightarrow\ w\in U_i
\end{equation}
holds for almost every $w$.
Indeed, for $T_i=[0,1]\sm U_i$,
\[
 0=\int_{T_i}H_w(5,i)\,dw
 =5\int_Q\int_{T_i} W_i(z,w)\,dw\,dz.
\]
The inner integral vanishes for almost every $z\in Q$ and hence for
almost every $z\in B$. By Lemmas~\ref{typical} and~\ref{upperlemma}
we can choose such $z_m\in B$ with $\rho(x,z_m)\to0$. Thus
$\int_{T_i}W_i(x,w)\,dw\le\rho(x,z_m)\to0$, which proves the assertion
at the root as well.

For distinct $i,j\in I$ we now have
\begin{equation}\label{nochange}
                       H_z(i,j)=0\qquad\text{for almost every }z\in Q.
\end{equation}
Otherwise, choose $z\in Q$ satisfying~\eqref{support} for which $S=\{w:W_i(x,w)W_j(z,w)>0\}$ has positive measure. By~\eqref{support},
$S\subseteq E_j$ up to a null set. Lemma~\ref{restrictions} gives
$W_5=1$ almost everywhere on $A_j\times S$. Thus by Fubini's theorem
$H_a(i,5)\ge 5\int_S W_i(x,w)\,dw>0$ for almost every $a\in A_j$.
Since $i,j\in I$ and $i\ne j$, this contradicts Lemma~\ref{restrictions}.

\begin{lemma}\label{charge}
For almost every $z\in B$ and every $i\in I$,
\[
                            s_i(z)\le H_z(i,i).
\]
\end{lemma}
\begin{proof}
Put $J=[4]\sm I$. Since $H_z(5,5)=1$, the row and column sums and
\eqref{nochange} give
\[
 t=1-H_z(i,i)=\sum_{u\in J}H_z(i,u)=\sum_{u\in J}H_z(u,i).
\]
If $t=0$, the desired inequality follows from $s_i(z)\le1$.
Suppose that $t>0$. For the first sum, an intermediate point $w$
contributes only if $W_i(x,w)W_u(z,w)>0$,
so $w\in U_i\cap U_u\subseteq E_i$ by~\eqref{support}. The same
holds in the second sum with $i$ and $u$ interchanged. Thus
\[
 t=5\int_{E_i}W_i(x,w)\sum_{u\in J}W_u(z,w)\,dw
 \le5\int_{E_i}\sum_{u\in J}W_u(z,w)\,dw.
\]

The positive second sum implies that some $u\in J$ satisfies
$\int_{E_i}W_u(x,w)\,dw>0$. By Lemma~\ref{restrictions}, all edges
between $A_i$ and $E_i$ have colour $5$, so $H_a(u,5)>0$ for almost
every $a\in A_i$. Hence $A_i\subseteq U_i\cap U_u\subseteq E_i$
up to null sets. The same colour restriction, together with balance
and $\mu(A_i)>0$, gives $\mu(E_i)\le1/5$.

As $i\notin J$, it follows that
\[
 s_i(z)\le5\int_{E_i}W_i(z,w)\,dw
 \le 5\mu(E_i)-5\int_{E_i}\sum_{u\in J}W_u(z,w)\,dw
 \le1-t=H_z(i,i).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{structure}]
The case $\mu(Z)=0$ is immediate. Otherwise, use the root $x$ fixed
in Section~\ref{sec:walks} and put $J=[4]\sm I$.
On $B$, Lemma~\ref{charge} gives
\[
 L(z)=\sum_{i=1}^4H_z(i,i)-1+d(z)
 \ge s(z)-1+\sum_{u\in J}H_z(u,u).
\]
By Lemmas~\ref{lower} and~\ref{upperlemma},
\begin{align*}
 D-\tfrac15
 &=\int_{B^c} L+\int_B L\\
 &\ge\int_{B^c} L+\int_B(s-1)+\int_B\sum_{u\in J}H_z(u,u)\,dz\\
 &\ge D-\tfrac15+\int_{B^c}L+\int_B\sum_{u\in J}H_z(u,u)\,dz.
\end{align*}
Since both additional integrals are nonnegative, equality holds
throughout. In particular, $L=0$ almost everywhere outside $B$, and
$H_z(u,u)=0$ for almost every $z\in B$ and every $u\in J$.
By Lemmas~\ref{typical} and~\ref{upperlemma}, the set of points in $B$
with $\rho(x,z)<1/50$ has positive measure. All diagonal entries of $H_z$
are positive there by the proof of Lemma~\ref{lower}. Hence $J=\varnothing$.

Since $I=[4]$, equation~\eqref{nochange} implies that for almost
every $z\in Q$, all off-diagonal entries of the submatrix of $H_z$
indexed by $[4]\times[4]$ vanish. Subtracting
the fifth row and column from the total sum gives
$\sum_{i=1}^4 H_z(i,i)=5-1-1+H_z(5,5)$. Thus
$L(z)=2+H_z(5,5)+d(z)\ge2$ on $Q$, so $Q=B$ up to a null set.

We now have $H_z=I_5$ for almost every $z\in Q$. Applying the
equality argument from Lemma~\ref{upperlemma} to each colour shows
that the functions $W_i(x,\cdot)$ are indicators and coincide with
$W_i(z,\cdot)$ for almost every $z\in Q$. Their supports partition
$[0,1]$ because $\sum_i W_i(x,\cdot)=1$. Write $V_0=Q$
and let $V_i$ be the support in colour $i\in[4]$. Each part has measure
$1/5$.

By Fubini's theorem and symmetry,
$W_i(y,w)=\one_{V_i}(y)$ for almost every $(y,w)\in[0,1]\times V_0$.
Consequently, for almost every $y$,
\[
 H_y(5,i)=5\int_{V_0}W_i(y,w)\,dw=\one_{V_i}(y)\qquad(i\in[4]).
\]

On $Q$ we have $d=0$ and $L=3$. Thus \eqref{trace} gives $D=4/5$.
But $D=\sum_{i=1}^4\mu(A_i\cap V_i)$ and each term is at most $1/5$.
Thus $V_i\subseteq A_i$ up to null sets. Since the $A_i$ are disjoint
and avoid $Q$, we have $A_i=V_i$ for every $i$.

For almost every $y\in V_i$, the triangle on $[4]\sm\{i\}$ in $P_y$
precludes any edge from $i$ to that triangle by Lemma~\ref{loop}.
As $H_y(5,i)=1$, column $i$ has no other positive entry. Row $i$ must
therefore have $H_y(i,5)=1$, that is, $5\int_{V_i} W_5(y,w)\,dw=1$.
Since $\mu(V_i)=1/5$ and $0\le W_5\le1$, equality forces $W_5=1$
almost everywhere on $V_i\times V_i$. Thus for almost every point of $V_i$, its colour-$5$ and colour-$i$
degrees are entirely contributed by $V_i$ and $V_0$, respectively.

For distinct $i,j\in[4]$, these degree equalities at the two ends of
almost every edge between $V_i$ and $V_j$ exclude colours $5,i,j$.
Together with the colour restrictions at $V_0$, this proves~\eqref{pattern}.

For distinct $i,j\in[4]$, choose $k,\ell$ so that $(i,j,k,\ell)$
is an even permutation of $[4]$, and set
\[
                    p_{ij}=25\int_{V_i\times V_j}W_k .
\]
Edges of colour $k$ incident with $V_i$ can join $V_i$ only to
$V_j$ or $V_\ell$. The density of colour $k$ between $V_i$ and
$V_\ell$ is $1-p_{i\ell}$, since $(i,\ell,j,k)$ is even. Integrating the degree in colour $k$
over $V_i$ gives $p_{ij}+1-p_{i\ell}=1$. Cycling $j,k,\ell$ shows
that $p_{ij}=p_i$ is independent of $j$. Reversing $i,j$ interchanges
the two permitted colours in the definition, so symmetry gives
$p_i+p_j=1$ for all $i\ne j$. Hence $p_i=1/2$ for all $i$.

The construction so far gives all the asserted colour restrictions
and densities. It remains to identify the exceptional set.
The closed-walk argument in the proof of Proposition~\ref{exact}
applies to any graphon satisfying~\eqref{pattern}, so $V_0\subseteq Z$
up to a null set. Suppose that $\mu(V_i\cap Z)>0$ for some
$i\in[4]$. Repeat the argument at a point $x'\in V_i\cap Z$ satisfying
the required full-measure conditions and $W_5(x',\cdot)=\one_{V_i}$.
The resulting partition again has five parts of measure $1/5$,
and all edges within parts have the same colour. As some part of the
new partition meets a part of the original partition in positive
measure, this common colour must be $5$. Moreover no colour-$5$ edge runs
between distinct old parts, so the two partitions coincide up to
permutation.

The centre of the new partition is the support of $W_5(x',\cdot)$
and therefore agrees with $V_i$ up to a null set. All edges between
this part and any other part would have a single colour, contradicting
the two equal colour densities between $V_i$ and the other outer parts.
Thus $Z=V_0$ up to a null set.

For the converse, the closed-walk argument gives $V_0\subseteq Z$,
and the dichotomy $\mu(Z)\in\{0,1/5\}$ forces equality up to a null set.
\end{proof}

\section{Proofs of the main results}\label{sec:mainproofs}
In this section we transfer Theorem~\ref{structure} to finite colourings
using rooted subgraph densities.

For edge-coloured graphs $F$ and $G$, let $t(F,G)$ be the number of
colour-preserving homomorphisms from $F$ to $G$ divided by
$|V(G)|^{|V(F)|}$. The graphon analogue $t(F,W)$ is obtained by integrating
the product of the corresponding edge weights. A sequence $(G_n)$
of complete graphs with a fixed colour set converges if $t(F,G_n)$
converges for every fixed edge-coloured simple graph $F$. Since the
test graphs form a countable family and $0\le t(F,G)\le1$, every such
sequence has a convergent subsequence by a diagonal argument.

The following is a special case of Lov\'asz and Szegedy's representation
theorem for compact decorated graphs.
\begin{theorem}[{\cite{LS}}]\label{graphonlimit}
Let $(G_n)$ be a convergent sequence of complete graphs edge-coloured
with colours in $[q]$, with $|V(G_n)|\to\infty$. There is a $q$-coloured graphon $W$
such that $t(F,G_n)\to t(F,W)$ for every fixed edge-coloured simple
graph $F$.
\end{theorem}

Here the decoration space is the discrete set $[q]$, whose singleton
indicators span all real-valued functions on it. See~\cite{L} for
background on graph limits.

We apply Theorem~\ref{graphonlimit} with $q=5$. If $|V(G_n)|=n$ and
$\max_{v,i}|d_i(v)-n/5|=o(n)$, then for each
$i\in[5]$ the homomorphism densities of a single edge and a two-edge
path, both monochromatic in colour $i$, tend to $1/5$ and $1/25$,
respectively.
Thus $g_i(x)=\int W_i(x,y)\,dy$ satisfies
$\int(g_i-1/5)^2=1/25-2/25+1/25=0$, so $W$ is balanced.

For a rooted edge-coloured simple graph $F$ on $s$ vertices and a
vertex $v$ of $G_n$, its rooted density at $v$ is the number of
colour-preserving injective homomorphisms from $F$ to $G_n$ sending
the root to $v$, divided by $n^{s-1}$. In $W$, the corresponding
rooted density at $x$ is the integral of the product of the edge
weights with the root fixed at $x$.

\begin{lemma}\label{moments}
Suppose $(G_n)$ is a sequence of five-edge-coloured complete graphs
with $|V(G_n)|=n$ that converges to a five-coloured graphon $W$.
Let $T_n$ and $T$ be the vectors of rooted densities of a fixed
finite family of rooted edge-coloured simple graphs in $G_n$ and $W$,
respectively. For a uniformly chosen vertex $v$, $T_n(v)$ converges
in distribution to $T(x)$, where $x$ is uniform on $[0,1]$.
Moreover, if $(v,w)$ is a uniformly chosen ordered pair of distinct
vertices and $c(vw)$ is the colour of $vw$, then for every $h\in[5]$
and every continuous function $\phi$ on the product of the two
density cubes,
\[
 \lim_{n\to\infty}\mathbb E\big[\one_{\{c(vw)=h\}}\phi(T_n(v),T_n(w))\big]
 =\iint W_h(x,y)\phi(T(x),T(y))\,dx\,dy .
\]
\end{lemma}
\begin{proof}
Write $T_n=(T_{n,1},\ldots,T_{n,k})$. For nonnegative integer
exponents $a_j,b_j$, consider the mixed moment
\[
 \mathbb E\left[\one_{\{c(vw)=h\}}
 \prod_{j=1}^k T_{n,j}(v)^{a_j}T_{n,j}(w)^{b_j}\right].
\]
Construct a test graph from $a_j$ copies of the $j$th rooted graph at
the first root and $b_j$ copies at the second, for each $j$. Identify
only the roots within each group, and join the two roots by an edge
of colour $h$. The resulting graph is simple. If it has $s$ vertices,
the number of maps identifying any further vertices is $O(n^{s-1})$.
Thus allowing such identifications and replacing $n(n-1)$ by $n^2$
changes the normalized count by $O(1/n)$. Convergence and Fubini's
theorem yield the limit
\[
 \iint W_h(x,y)\prod_{j=1}^k T_j(x)^{a_j}T_j(y)^{b_j}\,dx\,dy.
\]

The moments for one root are obtained by using just one group of
copies. The Stone--Weierstrass theorem~\cite{Stone} gives uniform
approximation of continuous functions by polynomials on the respective
density cubes, and the two assertions follow.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The lower bound is trivial for $\eta\ge4/5$. Suppose it fails for
some $0<\eta<4/5$.
For each positive integer $m$, choose a counterexample of order
$n_m\ge m$ with $\eps=\gamma=1/m$. The lower bounds on the other four degrees
also give $d_i(v)\le n_m-1-4(1-1/m)n_m/5$. By Theorem~\ref{graphonlimit} and the preceding degree calculation,
the sequence has a subsequence converging to a balanced graphon $W$.

Put $R_m(v)=2r(v)/n_m^4$. Each undirected pentagon containing $v$
has two orientations starting at $v$, so $R_m(v)$ is the sum of the
rooted densities over the rainbow assignments to a labelled $C_5$.
By Lemma~\ref{moments}, $R_m(v)\Rightarrow R(x)$ in distribution
for uniformly chosen roots. More than a proportion $1/5+\eta$ of
the vertices satisfy $R_m(v)<2/m$. Hence for every $a>0$, the
Portmanteau theorem~\cite{Billingsley} applied to the closed interval
$[0,a]$ gives
\[
 \mu\{x:R(x)\le a\}\ge\limsup_m\mathbb P(R_m(v)\le a)\ge1/5+\eta.
\]
Letting $a\downarrow0$ contradicts Theorem~\ref{structure}.

Sharpness follows from Proposition~\ref{exact}, since $m/(5m+1)\to1/5$
and $m^3=o((5m+1)^4)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{stability}]
It suffices to construct partitions with the required properties along
a further subsequence of every subsequence. Otherwise there is a
subsequence along which the minimum total normalized error, taken over
all partitions and colour permutations, stays bounded away from zero.
Here errors in vertex counts and edge counts are divided by $n$ and
$n^2$, respectively. By Theorem~\ref{graphonlimit} and the preceding degree calculation,
pass to a convergent subsequence with balanced limit $W$.

Put $R_n(v)=2r(v)/n^4$. By Lemma~\ref{moments}, as in the proof of
Theorem~\ref{main}, $R_n(v)$ converges in distribution to $R(x)$ for
uniformly chosen roots. Since $\max_{v\in X_n}R_n(v)=o(1)$, for every
fixed $a>0$ at least a proportion $\alpha$ of the vertices satisfy
$R_n(v)\le a$ for large $n$. The Portmanteau theorem~\cite{Billingsley}
gives $\mu\{x:R(x)\le a\}\ge\alpha$. Letting $a\downarrow0$ yields
$\mu(Z)\ge\alpha$.

By Theorem~\ref{structure}, after relabelling the colours, the central part
of $W$ is $Z$ and all edges within it have colour $5$.

Let $B_n$ be the number of ordered pairs of distinct vertices in
$X_n$ joined by an edge of colour other than $5$. For $a>0$ put
$\psi_a(t)=\max\{0,1-t/a\}$. For fixed $a$,
$\psi_a(R_n(v))=1-o(1)$ uniformly on $X_n$, so
\[
 (1-o(1))\frac{B_n}{n^2}
 \le \frac1{n^2}\sum_{v\ne w}\one_{\{c(vw)\ne5\}}
 \psi_a(R_n(v))\psi_a(R_n(w)).
\]
By the two-root assertion of Lemma~\ref{moments},
\begin{align*}
 &\limsup_n \frac{B_n}{n^2}\\
 &\qquad\le\iint (1-W_5(x,y))\psi_a(R(x))\psi_a(R(y))\,dx\,dy.
\end{align*}
By dominated convergence, as $a\downarrow0$ the integral on the right
tends to $\iint_{Z\times Z}(1-W_5(x,y))\,dx\,dy=0$. Hence $B_n=o(n^2)$.

For $0\le i\le4$ put $\lambda_0=5$ and $\lambda_i=i$ for $i>0$.
Let $N_i(v)$ be the neighbourhood of $v$ in colour $\lambda_i$.
For $i,j\in\{0,\ldots,4\}$ and $k\in[5]$, let $b_{ijk}(v)$ be
the number of ordered pairs $(y,z)\in N_i(v)\times N_j(v)$ with
$y\ne z$ and $c(yz)=k$, divided by $n^2$. Its graphon counterpart is
\[
 b_{ijk}(x)=\iint W_{\lambda_i}(x,y)W_{\lambda_j}(x,z)W_k(y,z)\,dy\,dz .
\]

In either setting define
\[
 F=\sum_{i,j=0}^4\sum_{k=1}^5
 \left(b_{ijk}-\frac{\one_{\{k\in\OK_{ij}\}}}{25|\OK_{ij}|}\right)^2.
\]
By Theorem~\ref{structure}, for almost every $x\in Z$ its colour
neighbourhoods are exactly the five parts of the graphon partition;
the prescribed colour densities then give $F(x)=0$.

For fixed $a>0$, nonnegativity of $F$ and the uniform bound on $R_n$
over $X_n$ give
\[
 (1-o(1))\frac1n\sum_{v\in X_n}F(v)
 \le\frac1n\sum_v F(v)\psi_a(R_n(v)).
\]
Since the $b_{ijk}$ are rooted triangle densities, Lemma~\ref{moments}
applies to their joint vector with the rooted rainbow pentagon density.
Taking limits yields
\[
 \limsup_n\frac1n\sum_{v\in X_n}F(v)
 \le\lim_n\frac1n\sum_v F(v)\psi_a(R_n(v))
 =\int F(x)\psi_a(R(x))\,dx .
\]
The integral on the right tends to zero as $a\downarrow0$, again
by dominated convergence. Hence $\sum_{v\in X_n}F(v)=o(n)$.

For $v\in X_n$, write $q_n(v)=|\{w\in X_n\sm\{v\}:c(vw)\ne5\}|$.
The two estimates give
\[
 \sum_{v\in X_n}\bigl(F(v)+q_n(v)/n\bigr)=o(n).
\]
Since $|X_n|\ge\alpha n$, there exists $v_n\in X_n$ with
$F(v_n)+q_n(v_n)/n=o(1)$. Write $v=v_n$ and take
$V_0=N_0(v)\cup\{v\}$ and $V_i=N_i(v)$ for $i\in[4]$.
The degree condition gives $|V_i|=n/5+o(n)$ for each $i$,
and $q_n(v)=o(n)$ gives $|X_n\sm V_0|=o(n)$.

For $i\ne j$, $n^2b_{ijk}(v)$ counts edges of colour $k$ between
the two neighbourhoods; for $i=j$, it counts internal edges twice.
The edges incident with $v$ contribute at most $O(n)$ to the counts
in the partition. Since $F(v)=o(1)$, each forbidden colour occurs
on $o(n^2)$ edges of the corresponding pair of parts. For each
permitted colour between distinct outer parts $V_i$ and $V_j$,
the count is $n^2/50+o(n^2)=\tfrac12|V_i||V_j|+o(n^2)$.
This proves the assertion.
\end{proof}

\begin{corollary}\label{finitegap}
Under the hypotheses of Theorem~\ref{stability}, there exist sets
$Y_n\supseteq X_n$ with $|Y_n|=(1/5+o(1))n$ and
$\max_{v\in Y_n}r(v)=o(n^4)$.
\end{corollary}
\begin{proof}
Take the partition given by Theorem~\ref{stability} and recolour the
$o(n^2)$ edges whose colours are forbidden by~\eqref{pattern}, using
a permitted colour on each edge. In the resulting
colouring no rainbow pentagon meets $V_0$, by the closed-walk argument
of Proposition~\ref{exact}. Each rainbow pentagon meeting $V_0$ in the
original colouring contains a recoloured edge, and each edge lies on
at most $6\binom{n-2}{3}=O(n^3)$ pentagons. Hence
$\sum_{v\in V_0}r(v)=o(n^5)$.

By Markov's inequality, there is a sequence $\delta_n\to0$ such that all but $o(n)$ vertices of $V_0$
satisfy $r(v)\le\delta_n n^4$. Let $Y_n$ be the union of these vertices
and $X_n$. Since $|X_n\sm V_0|=o(n)$ and $|V_0|=n/5+o(n)$, the set $Y_n$
has the required size. The hypothesis on rooted pentagon counts
in Theorem~\ref{stability} and the choice of $\delta_n$ give the
required uniform bound.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used OpenAI Codex for mathematical exploration, checking
arguments, organizing the manuscript and editing the text. The authors
are responsible for the mathematical statements, proofs, references
and final text.

\end{document}